\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[width=167mm,height=250mm,headsep=6mm,heightrounded]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={One-cusped hyperbolic five-manifolds},
 pdfauthor={Qilong Guo},
 pdfsubject={Right-angled polytopes and hyperbolic manifolds with one cusp}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\theoremstyle{definition}
\newtheorem{defn}[prop]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\Act}{\mathcal A}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\vol}{vol}

\title{One-cusped hyperbolic five-manifolds}
\author{Qilong Guo}
\date{}
\begin{document}
\begin{abstract}
We construct infinitely many pairwise non-isometric complete orientable
hyperbolic five-manifolds of finite volume with exactly one cusp.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}

\section{Introduction}

In which dimensions do complete hyperbolic manifolds of finite volume with exactly one cusp exist?
In dimension three, hyperbolic knot complements in $S^3$ provide familiar examples.
Kolpakov and Martelli~\cite{KM} constructed examples in dimension four.
As far as we know, the manifolds constructed here are the first examples in dimension five.

Truncating all cusps gives a compact manifold with one closed flat boundary component per cusp.
Farrell and Zdravkovska~\cite{FZ} asked whether every closed connected flat manifold
can occur, up to diffeomorphism, as the \emph{entire} boundary~\cite[p.~285]{LR}.
McReynolds~\cite{McR} proved that each occurs as \emph{one} boundary component.
Requiring it to be the only one imposes restrictions.
The $\eta$-invariant obstruction of Long and Reid~\cite{LR00} rules out two of the six
closed orientable flat three-manifolds as the sole cusp section of an orientable
hyperbolic four-manifold.

Long and Reid~\cite[p.~286]{LR} asked in which dimensions $n\ge4$ a single cusp is possible
when its cross-section is left unspecified. For $n\ge5$, the question appears in
Rizzi~\cite[Question~1.5]{Riz} and in the \emph{K3} problem list~\cite[Problem~5.14]{K3},
where it was posed by Reid. Chen and Rizzi~\cite[p.~1077]{CR} noted that it remained open
in all these dimensions.

We answer the question in dimension five using the right-angled polytope
$P=P^5\subset\HH^5$ described in~\cite[Section~1.1]{IMM}.

\begin{thm}\label{main}
For every positive odd integer $m$ there is a connected orientable complete
hyperbolic five-manifold $M_m$ with exactly one cusp and
\[
                   \vol(M_m)=4m\,\vol(P).
\]
In particular there are infinitely many pairwise non-isometric
one-cusped hyperbolic five-manifolds.
\end{thm}

\noindent\emph{Structure of the proof.}
Section~\ref{sec:pre} determines the facets and vertices of $P$ and describes the horospherical
sections at its ideal vertices. In Section~\ref{sec:gluing} we construct an auxiliary hyperbolic
manifold $X_m$ by gluing $320m$ copies of $P$, called chambers. A facet coloring and a cyclic index
determine the gluings.

Section~\ref{sec:lift} defines the group $H$ of order $80$ generated by even sign changes and a cyclic
permutation of the coordinates. In Sections~\ref{sec:labels} and~\ref{sec:group} we lift its action on $P$
to the disjoint union of the chambers and show that it descends to $X_m$.
We prove freeness in Section~\ref{sec:free} and compute the volume of $M_m=X_m/H$ in Section~\ref{sec:volumes}.

In Section~\ref{sec:cusp} we show that $X_m$ has twenty cusps, two for each ideal vertex of $P$.
The group $H$ acts transitively on them, so $M_m$ has just one cusp. Its section meets the
image of every chamber, which also proves that $M_m$ is connected.

\newpage
\section{Preliminaries}\label{sec:pre}
\begingroup
\setlength{\abovedisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{1pt}
\setlength{\belowdisplayshortskip}{2pt}
\subsection{Facets and vertices of the chamber}\label{sec:chamber}
We first determine the facets and vertices of $P$ using the Klein model.
In this model the supporting hyperplanes are affine hyperplanes restricted to the open ball.

Let $I=\Z/5=\{0,1,2,3,4\}$ and $\F=\Z/2$. All coordinate indices are taken modulo five.
Define the cyclic permutation $C:I\to I$ by $C(i)=i+1$. We also denote by $C$ the two
linear maps $C:\R^5\to\R^5$ and $C:\F^5\to\F^5$ induced by this permutation.
In each space, $Ce_i=e_{C(i)}=e_{i+1}$, where $e_i$ is the $i$th standard basis vector.

For $z\in\F^5$ let $\wt(z)=|\{i\in I:z_i=1\}|$ be its weight. The subspace
\[
 E=\{(z_0,z_1,z_2,z_3,z_4)\in\F^5:
                    z_0+z_1+z_2+z_3+z_4=0\}
\]
consists of the vectors of even weight. It has dimension four and is invariant under $C$.
Define $\sigma:\F^5\to\{-1,1\}^5$ by
\[
 \sigma(z)=\sigma_z=\big((-1)^{z_0},(-1)^{z_1},(-1)^{z_2},(-1)^{z_3},(-1)^{z_4}\big)\in\R^5.
\]
The Klein ball is $B^5=\{p\in\R^5:\|p\|<1\}$, where the norm and dot product on $\R^5$ are Euclidean.
The sixteen sign vectors $\sigma_z$ with $z\in E$ define
\begin{equation}\label{chamber}
 Q=\{p\in\R^5:\sigma_z\cdot p\le1\text{ for all }z\in E\},
 \qquad P=Q\cap B^5 .
\end{equation}
For $z\in E$ let $F_z=\{p\in P:\sigma_z\cdot p=1\}$. For $p\in\R^5$ put
\[
 \Act(p)=\{z\in E:\sigma_z\cdot p=1\}.
\]
For $p\in Q$, the set $\Act(p)$ lists the labels of the inequalities in~\eqref{chamber}
that hold with equality at $p$. For $p\in P$, these are precisely the labels of the facets through $p$.

The next lemma determines the facets and vertices of $P$.
\begin{lem}\label{poly}\leavevmode
\begin{enumerate}
\renewcommand{\theenumi}{\arabic{enumi}}
\renewcommand{\labelenumi}{\textup{(\theenumi)}}
\item\label{poly:facets}
The sixteen sets $F_z$, $z\in E$, are precisely the facets of $P$.
\item\label{poly:vertices}
The closure of $P$ in $\R^5$ is the bounded polytope $Q$.
The table lists its $26$ vertices and the number of facets at each.
\[
\begin{array}{llcc}
\textup{Type}&\textup{Vertex }p&\textup{Number of vertices}&\textup{Facets at $p$}\\ \hline
\textup{Finite}&\sigma_s/3,\quad s\in\F^5\setminus E&16&5\\
\textup{Ideal}&\nu_{i,u}=(-1)^u e_i,\quad i\in I,\ u\in\F&10&8
\end{array}
\]
The ten ideal vertices are the only points of $Q$ on $\partial B^5$.
\end{enumerate}
\end{lem}

\endgroup
\begin{proof}
\setlength{\abovedisplayskip}{3pt}
\setlength{\belowdisplayskip}{3pt}
\textup{(\ref{poly:facets})} \emph{Facets.}
If $\|p\|<1/\sqrt5$, then $p\in B^5$ and $\sigma_z\cdot p\le\|\sigma_z\|\,\|p\|=\sqrt5\,\|p\|<1$ for every $z\in E$. Thus $P$ contains an open ball about the origin and has dimension five.\par For $z\in E$ put $p_z=\sigma_z/5$. Then
\[
 \|p_z\|^2=1/5,\qquad \sigma_z\cdot p_z=1,\qquad
 \sigma_w\cdot p_z=1-\tfrac25\wt(z+w)<1\quad(w\in E\setminus\{z\}).
\]
Thus $F_z$ contains a relatively open neighborhood of $p_z$ in its hyperplane and is a facet distinct from every $F_w$ with $w\ne z$.

Conversely, let $p$ be a relative interior point of a facet $F$ of $P$.
Some inequality is an equality at $p$, say $\sigma_z\cdot p=1$, since otherwise $p$ would be interior to $P$.
If $\sigma_z\cdot x<1$ for some $x\in F$, the segment from $x$ to $p$ could be extended
slightly beyond $p$ in $F$, violating the inequality. Hence $F\subseteq F_z$.
Both are facets, so $F=F_z$.

\smallskip
\noindent\textup{(\ref{poly:vertices})} \emph{Vertices.}
Let $S\subset\R^5$ be the set of points in the table.
We first verify that $S\subseteq Q$ and count the inequalities that hold with equality at each point of $S$.
For $\nu_{i,u}=(-1)^u e_i$, we have $\sigma_z\cdot\nu_{i,u}=(-1)^{z_i+u}$.
Equality holds precisely when $z_i=u$, leaving three freely chosen entries and a fourth
determined by parity. This gives eight labels.
For $s\in\F^5\setminus E$ and $z\in E$ the weight of $z+s$ is odd, so
\[
 \sigma_z\cdot(\sigma_s/3)=(5-2\wt(z+s))/3\le1.
\]
Equality holds if and only if $\wt(z+s)=1$, that is, $z+s=e_i$ for some $i\in I$. Hence the five labels are $z=s+e_i$, $i\in I$. This proves $S\subseteq Q$.
\newpage\enlargethispage{9pt}\begingroup\setlength{\abovedisplayskip}{3pt}\setlength{\belowdisplayskip}{3pt}\setlength{\abovedisplayshortskip}{1pt}\setlength{\belowdisplayshortskip}{3pt}\noindent\emph{The convex hull.} Since $S\subseteq Q$ and $Q$ is convex, $\operatorname{conv} S\subseteq Q$.
Conversely, fix $p\in Q$ and put $f(p)=\max_{z\in E}\sigma_z\cdot p\le1$.
For each $i\in I$ choose $\delta_i\in\{-1,1\}$ so that $p_i=\delta_i|p_i|$.
If $p_i=0$, either sign may be chosen.
We express $p$ as a nonnegative combination of points of $S$ with coefficients summing to $f(p)$.
Assign any remaining weight to $0=(e_0+(-e_0))/2$.

\smallskip
\noindent\emph{Case 1. There exists $z\in E$ such that}
\[ (-1)^{z_i}=\delta_i\qquad\text{for every }i\in I\text{ with }p_i\ne0. \]
If some $p_i=0$, choose $z_i$ last so that $z$ has even weight. Otherwise this condition holds exactly when $p$ has an even number of negative coordinates.
Each term $(-1)^{z_i}p_i$ attains its upper bound $|p_i|$, so $f(p)=\sum_i|p_i|\le1$ and $p=\sum_i|p_i|(\delta_i e_i)$.
\par\smallskip
\noindent\emph{Case 2. For every $z\in E$ there exists $i\in I$ such that}
\[ p_i\ne0\qquad\text{and}\qquad (-1)^{z_i}\ne\delta_i. \]
All five coordinates are nonzero and an odd number are negative, so $\delta=(\delta_i)_{i\in I}=\sigma_s$ for some $s\in\F^5\setminus E$.
Each $\sigma_z$, $z\in E$, differs from $\delta$ in an odd number of signs.
Each disagreement replaces $|p_i|$ by $-|p_i|$. Since all $|p_i|>0$, the maximum occurs for a single disagreement at an index minimizing $|p_i|$.
Put $r=\min_i|p_i|$. Then $f(p)=\sum_i|p_i|-2r$.
Taking $r$ from each $|p_i|$ gives
\[
 p=3r\,\frac{\sigma_s}{3}+\sum_i(|p_i|-r)\delta_i e_i,\qquad
 3r+\sum_i(|p_i|-r)=\sum_i|p_i|-2r=f(p)\le1.
\]
\par\noindent\emph{Vertices.}
Since $Q=\operatorname{conv}S$, it is bounded and all its vertices lie in $S$.
We check the converse.

Fix $v\in S$. The linear function $\ell_v:\R^5\to\R$, $\ell_v(p)=v\cdot p$, has a unique
maximum on $S$ at $v$. For $v=\pm e_i$ only $v$ attains the value $1$.
For $v=\sigma_s/3$, the value at $v$ is $5/9$, while
\[
 \ell_v(\pm e_i)\le1/3,\qquad
 \ell_v(\sigma_{s'}/3)=(5-2\wt(s+s'))/9<5/9\quad(s'\ne s).
\]
By linearity the maximum on $Q=\operatorname{conv} S$ is also attained only at $v$.
Thus $v$ cannot lie in the interior of a nontrivial segment in $Q$, so it is a vertex.
\par The points $\sigma_s/3$ have norm $\sqrt5/3<1$, and the points $\pm e_i$ have norm one.
Since the closed unit ball is convex, it contains $Q$. Its strict convexity implies that
the open segment between any two distinct points of $Q$ lies in $B^5$.
Consequently every point of $Q$ on the unit sphere must be a vertex, and
$Q\cap\partial B^5=\{\pm e_i:i\in I\}$.
For $p\in Q$ the points $tp$, $0\le t<1$, belong to $P$ and converge to $p$ as $t\to1$.
Hence $\overline P=Q$, and the two rows of the table give precisely the finite and ideal vertices.
\endgroup\end{proof}

\subsection{Right angles and horospherical sections}\label{sec:hor}
\begingroup\setlength{\topsep}{3pt}\begin{lem}\label{links}\leavevmode
\begin{enumerate}
\renewcommand{\theenumi}{\arabic{enumi}}
\renewcommand{\labelenumi}{\textup{(\theenumi)}}
\item\label{links:angles}
For distinct $z,w\in E$, the facets $F_z,F_w$ meet in $\HH^5$ if
and only if $\wt(z+w)=2$, in which case they meet orthogonally along
a ridge. If $\wt(z+w)=4$, their closures meet only at $(-1)^{z_i}e_i$,
where $i\in I$ is the unique index with $z_i=w_i$.
\item\label{links:cube}
Fix $i\in I$ and $u\in\F$. Every sufficiently small
horospherical section of $P$ centered at $\nu_{i,u}$ is a Euclidean
four-cube. Its facets correspond to the eight labels $z\in E$ with $z_i=u$.
Truncating all ten ends leaves a compact set, and $P$ has finite volume.
\end{enumerate}
\end{lem}\endgroup

\begin{proof}
\textup{(\ref{links:angles})} \emph{Intersections and angles.}
To compute dihedral angles, we pass from the Klein model to the hyperboloid model.
On $\R^{5,1}=\R^5\times\R$ we use the Lorentz form
$\langle (x,t),(y,s)\rangle_{\mathrm L}=x\cdot y-ts$, where $x,y\in\R^5$ and $t,s\in\R$.
Let $\mathcal H=\{X=(x,t)\in\R^{5,1}:\langle X,X\rangle_{\mathrm L}=-1,\ t>0\}$.
Table~\ref{tab:models} gives the isometry $\Phi:B^5\to\mathcal H$ and its inverse.
\begingroup
\setlength{\intextsep}{4pt plus 1pt minus 2pt}\setlength{\abovecaptionskip}{2pt}\setlength{\belowcaptionskip}{2pt}
\begin{table}[!ht]
\small
\caption{The Klein and hyperboloid models of $\HH^5$}\label{tab:models}
\centering
\renewcommand{\arraystretch}{1.00}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Object & Klein model & Hyperboloid model\\
\midrule
Point & $p=x/t$ & $X=(p,1)/\sqrt{1-\|p\|^2}$\\
Half-space & $\sigma_z\cdot p\le1$ & $\sigma_z\cdot x\le t$\\
Supporting hyperplane & $\sigma_z\cdot p=1$ & $\sigma_z\cdot x=t$\\
Normal & $\sigma_z$ (Euclidean) & $(\sigma_z,1)$ (Lorentzian)\\
\bottomrule
\end{tabular*}
\end{table}
\endgroup
\newpage
For $z\in E$ and $X=(x,t)=\Phi(p)$, we have
$\langle X,(\sigma_z,1)\rangle_{\mathrm L}=t(\sigma_z\cdot p-1)$.
When $\sigma_z\cdot p=1$, the vector $(\sigma_z,1)$ lies in the tangent space $X^{\perp_{\mathrm L}}$
and is normal to the supporting hyperplane in the hyperbolic metric.
For distinct labels $z,w\in E$, the Lorentz inner product of the two normals is
\[
  \langle(\sigma_z,1),(\sigma_w,1)\rangle_{\mathrm L}
  =\sigma_z\cdot\sigma_w-1=4-2\wt(z+w).
\]
Since $z\ne w$, we have $z+w\in E\setminus\{0\}$, so $\wt(z+w)$ is two or four.

\smallskip
\noindent\emph{Case 1. $\wt(z+w)=2$.}
Take $p=(\sigma_z+\sigma_w)/6$. The two positions where the signs differ give zeros,
and the other three entries have absolute value $1/3$. Thus $\|p\|^2=1/3$ and
$\sigma_u\cdot p\le\sum_i|p_i|=1$ for all $u\in E$, so $p\in P$.
Equality requires matching the three nonzero signs. Parity leaves exactly two choices
for the remaining signs, both accounted for by $z,w$. Hence $\Act(p)=\{z,w\}$.
Near $p$ the other inequalities are strict, so the two independent equalities cut out
a face of dimension three, a ridge. The Lorentz product vanishes, giving dihedral angle $\pi/2$.

\smallskip
\noindent\emph{Case 2. $\wt(z+w)=4$.}
Let $i$ be the unique index where $z_i=w_i$. At a common point $p$ of the closures,
adding the two equalities gives $2=(\sigma_z+\sigma_w)\cdot p=2(-1)^{z_i}p_i$.
Since $\|p\|\le1$, all other coordinates vanish. Thus $p=\nu=(-1)^{z_i}e_i$.
Conversely, for $u\in\{z,w\}$ the open segment from $\sigma_u/5$ to $\nu$ lies in $F_u$.
Hence both closures contain $\nu$, and they meet nowhere else.

\par\smallskip
\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
\setlength{\intextsep}{4pt}
\noindent\textup{(\ref{links:cube})} \emph{The section at $e_0$.}
Coordinate permutations and even sign changes permute the vectors $\sigma_z$, $z\in E$, so they preserve $P$.
They act transitively on the ideal vertices $\{\pm e_i:i\in I\}$. Indeed, we can move the nonzero
coordinate to position $0$ and, if necessary, reverse signs in positions $0$ and $1$.
Thus it suffices to compute the section at $e_0$.

\enlargethispage{9pt}
We now switch from the Klein model $B^5$ to the upper half-space model $\mathcal U=\R^4\times(0,\infty)$.
The isometry $\Psi:B^5\to\mathcal U$ sends $e_0$ to infinity, so horospheres centered at $e_0$
become horizontal planes $t=t_0$ with $t_0>0$.
Write $p=(p_0,p')$ with $p'=(p_1,p_2,p_3,p_4)\in\R^4$ and $\sigma_z=((-1)^{z_0},\sigma'_z)$ with $\sigma'_z\in\R^4$.
The first row of Table~\ref{tab:upper} gives $\Psi$ and its inverse $\Psi^{-1}:\mathcal U\to B^5$.
\begingroup
\setlength{\intextsep}{4pt plus 1pt minus 2pt}\setlength{\abovecaptionskip}{2pt}\setlength{\belowcaptionskip}{2pt}
\begin{table}[!ht]
\small
\caption{The Klein and upper half-space models of $\HH^5$ at $e_0$}\label{tab:upper}
\centering
\renewcommand{\arraystretch}{1.04}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Object & Klein model & Upper half-space model\\
\midrule
\addlinespace[2pt]
Point & $\displaystyle p=\frac{(\|y\|^2+t^2-1,\,2y)}{\|y\|^2+t^2+1}$
      & $\displaystyle (y,t)=\left(\frac{p'}{1-p_0},
         \frac{\sqrt{1-\|p\|^2}}{1-p_0}\right)$\\
\addlinespace[4pt]
Ideal vertex & $e_0=(1,0,0,0,0)$ & $\infty$\\
Horosphere centered at $e_0$ & $\sqrt{1-\|p\|^2}=t_0(1-p_0)$ & $t=t_0$\\
Open horoball centered at $e_0$ & $\sqrt{1-\|p\|^2}>t_0(1-p_0)$ & $t>t_0$\\
\midrule
Half-space ($z_0=0$) & $\sigma_z\cdot p\le1$ & $\sigma'_z\cdot y\le1$\\
Supporting hyperplane ($z_0=0$) & $\sigma_z\cdot p=1$ & $\sigma'_z\cdot y=1$ (vertical plane)\\
\midrule
Half-space ($z_0=1$) & $\sigma_z\cdot p\le1$ & $\|y-\sigma'_z/2\|^2+t^2\ge1$\\
Supporting hyperplane ($z_0=1$) & $\sigma_z\cdot p=1$ & $\|y-\sigma'_z/2\|^2+t^2=1$ (hemisphere)\\
\bottomrule
\end{tabular*}
\end{table}
\endgroup

Since $\sigma_z\cdot e_0=(-1)^{z_0}$, the closure of $F_z$ contains $e_0$ exactly when $z_0=0$.

\smallskip
\noindent\emph{Case 1. $z_0=0$ (the eight incident facets).}
Since $y=p'/(1-p_0)$ and $1-p_0>0$, we have
\[
 \sigma_z\cdot p\le1
 \iff p_0+\sigma'_z\cdot p'\le1
 \iff \sigma'_z\cdot y\le1.
\]
Since $z\in E$, the normals $\sigma'_z$ have an even number of minus signs.
Table~\ref{tab:normals} pairs $z$ with $z+d_0$, where $d_0=e_1+e_2+e_3+e_4\in E$, so $\sigma'_{z+d_0}=-\sigma'_z$.
\begingroup
\setlength{\intextsep}{4pt plus 1pt minus 2pt}\setlength{\abovecaptionskip}{2pt}\setlength{\belowcaptionskip}{2pt}
\begin{table}[!ht]
\small
\caption{The four pairs of opposite normals in the horizontal section at $e_0$}\label{tab:normals}
\centering
\renewcommand{\arraystretch}{1.02}
\begin{tabular*}{0.94\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
$j$ & $z$ & $n_j=\sigma'_z$ & $z+d_0$ & $-n_j=\sigma'_{z+d_0}$\\
\midrule
$1$ & $0$       & $(1,1,1,1)$   & $d_0$     & $(-1,-1,-1,-1)$\\
$2$ & $e_3+e_4$ & $(1,1,-1,-1)$ & $e_1+e_2$ & $(-1,-1,1,1)$\\
$3$ & $e_2+e_4$ & $(1,-1,1,-1)$ & $e_1+e_3$ & $(-1,1,-1,1)$\\
$4$ & $e_2+e_3$ & $(1,-1,-1,1)$ & $e_1+e_4$ & $(-1,1,1,-1)$\\
\bottomrule
\end{tabular*}
\end{table}
\endgroup

Each row gives two inequalities, $n_j\cdot y\le1$ and $-n_j\cdot y\le1$, or equivalently $|n_j\cdot y|\le1$.
The four vectors $n_j$ are pairwise orthogonal and have length two. Thus the vectors $v_j=n_j/2$
form an orthonormal basis of $\R^4$. In this basis the bounds $|v_j\cdot y|\le1/2$ on the four
coordinates of $y$ cut out the cube $K=[-1/2,1/2]^4$ at every height.

\newpage
\noindent\emph{Case 2. $z_0=1$ (the eight nonincident facets).}
Now $\sigma_z=(-1,\sigma'_z)$. Substituting $p=\Psi^{-1}(y,t)$ from Table~\ref{tab:upper} gives
\[
 \sigma_z\cdot p\le1
 \iff -(\|y\|^2+t^2-1)+2\sigma'_z\cdot y\le\|y\|^2+t^2+1
 \iff \sigma'_z\cdot y\le\|y\|^2+t^2.
\]
Moving all terms to the right and completing the square using $\|\sigma'_z/2\|^2=1$, we obtain
\[
 0\le \|y\|^2-\sigma'_z\cdot y+t^2
   =\|y-\sigma'_z/2\|^2+t^2-1.
\]
Thus $\|y-\sigma'_z/2\|^2+t^2\ge1$. This describes the region on or outside the Euclidean hemisphere
of radius one centered at $(\sigma'_z/2,0)$.
If $t>1$, then $\|y-\sigma'_z/2\|^2+t^2\ge t^2>1$ for every $y\in\R^4$.
Thus all eight inequalities are strict above height one.

\smallskip
\noindent\emph{Combining the two cases.}
For every $t_0>1$ we obtain
\[
 \Psi(P)\cap\{t=t_0\}=K\times\{t_0\},\qquad
 \Psi(P)\cap\{t>t_0\}=K\times(t_0,\infty).
\]
On $t=t_0$ the metric $(\|dy\|^2+dt^2)/t^2$ restricts to $\|dy\|^2/t_0^2$.
The section at $e_0$ is therefore a Euclidean four-cube of side $1/t_0$.
The labels $z$ and $z+d_0$ with $z_0=0$ give opposite facets, as used in Section~\ref{sec:cusp}.
By symmetry the section at any ideal vertex $\nu_{i,u}$ is also a four-cube.
Its eight facets correspond to the labels $z\in E$ with $z_i=u$, since $\sigma_z\cdot\nu_{i,u}=(-1)^{z_i+u}$.
\par\smallskip
\noindent\emph{Truncation and volume.}
Since $y$ stays in the bounded cube $K$ by Case~1, Table~\ref{tab:upper} shows that $p\to e_0$
if and only if $t\to\infty$. By symmetry, for a sufficiently large common $t_0>1$,
the ten regions $t>t_0$, each with its ideal vertex adjoined, are pairwise disjoint open
neighborhoods in $Q$. Their complement is compact and lies in $P$ by Lemma~\ref{poly}.
Each region $K\times(t_0,\infty)$ has volume
$\int_{t_0}^{\infty}\int_K t^{-5}\,dy\,dt=1/(4t_0^4)$.
Hence $P$ has finite volume.
\end{proof}
\subsection{Two quadratic forms}\label{sec:forms}
For the gluing construction we need a test for whether two different facets meet in the open ball.
We express this test in terms of their labels using the quadratic form $q$.
A second form $b$ will make the pairings compatible with even sign changes.
For $x,y\in\F^5$ write $x\cdot y=\sum_i x_i y_i\in\F$. Define two quadratic forms $q,b:E\to\F$ by
\[
 q(x)=\sum_{i<j}x_i x_j=\frac{\wt(x)}{2}\bmod 2,\qquad
 b(x)=x\cdot Cx=\sum_i x_i x_{i+1}.
\]
Indeed, $\binom{\wt(x)}2\equiv\wt(x)/2\pmod2$ for even weights.
If $z\ne w$, the only possible weights of $z+w$ are two and four, on which $q$ takes
the values one and zero, respectively. Lemma~\ref{links} therefore gives
\[
 F_z\cap F_w\ne\varnothing
 \quad\Longleftrightarrow\quad \wt(z+w)=2
 \quad\Longleftrightarrow\quad q(z+w)=1.
\]
Define the linear map $T=C+C^{-1}:\F^5\to\F^5$. It preserves $E$,
and we write $T+a$ for $T+a\,\mathrm{id}_E$ on $E$ when $a\in\F$.

\begin{lem}\label{quad}
Both forms are $C$-invariant. For all $x,y\in E$,
\begin{align}
 q(x+y)&=q(x)+q(y)+x\cdot y, \label{qform}\\
 b(x+y)&=b(x)+b(y)+x\cdot Ty. \label{bform}
\end{align}
In particular, $x\cdot x=x\cdot Tx=0$. On $E$, $T^2+T=\mathrm{id}_E$, so $T$ and $T+1$ are inverses.
\end{lem}
\begin{proof}
Cyclic shifts preserve weights and adjacency of indices, hence preserve both forms.
In the expansion of $q(x+y)$ the mixed terms sum to
\[
 \sum_{i<j}(x_i y_j+x_jy_i)=\sum_{i\ne j}x_i y_j
   =\Big(\sum_i x_i\Big)\Big(\sum_j y_j\Big)-x\cdot y=x\cdot y,
\]
since $x,y\in E$ and $-1=1$ in $\F$. For $b(x+y)$ the mixed terms are
$x\cdot Cy+y\cdot Cx=x\cdot(C+C^{-1})y=x\cdot Ty$.
Setting $y=x$ in the two identities gives $x\cdot x=x\cdot Tx=0$.

On $E$ the operator $1+C+C^2+C^3+C^4$ vanishes because each output coordinate is the coordinate sum.
In characteristic two, $T^2=C^2+C^{-2}=C^2+C^3$.
Thus $T(T+1)=T^2+T=C^2+C^3+C+C^4=1$ on $E$, proving invertibility.
\end{proof}
\newpage
\begingroup\linespread{0.945}\selectfont\enlargethispage{7pt}\section{The auxiliary manifold \texorpdfstring{$X_m$}{Xm}}\label{sec:gluing}

Fix a positive odd integer $m$. We first specify the set $\mathcal D_m$ indexing the chambers.
Let
\[
 V=\F\oplus E\oplus\F,\qquad
 \mathcal D_m=V\times\Z/(5m).
\]
For each $d=(v,j)\in\mathcal D_m$ take one copy $P_d=P\times\{d\}$ of $P$.
Here $v=(a,x,h)\in V$ is the vector label and $j\in\Z/(5m)$ is the cyclic index.
Fix an orientation of $P$. The first coordinate $a\in\F$ records whether $P_d$ carries
this orientation ($a=0$) or the opposite orientation ($a=1$).
A pairing along $F_z$ changes $x\in E$ to $x+z$, so the change in $x$ identifies the facet.
The last coordinate $h\in\F$ changes to $h+q(z)$ and distinguishes local sectors with the same pair $(a,x)$.

Since $|V|=64$, the disjoint union $\mathcal P_m=P\times\mathcal D_m$ consists of $320m$ chambers.
We write $(p,v,j)$ for $(p,d)\in\mathcal P_m$.
Section~\ref{sec:local} combines the rules for $v$ and $j$ to construct the hyperbolic manifold $X_m$.

\begingroup\setlength{\abovedisplayskip}{3pt}\setlength{\belowdisplayskip}{3pt}\setlength{\abovedisplayshortskip}{1pt}\setlength{\belowdisplayshortskip}{2pt}\subsection{Facet colors and local gluing}\label{sec:color}
We adapt the coloring construction of Kolpakov, Martelli and Tschantz~\cite[Section~2.1]{KMT}.
Since $E$ indexes the facets of $P$, we define the \emph{facet coloring} by
\[
 \lambda:E\longrightarrow V,\qquad z\longmapsto (1,z,q(z)).
\]
The vector $\lambda(z)$ is called the \emph{color} of $F_z$.
If one of the two chambers glued along $F_z$ has vector label $v\in V$, the other has vector label $v+\lambda(z)$.
Since the same rule must take $v+\lambda(z)$ back to $v$, we need $2\lambda(z)=0$, which holds automatically over $\F$.

Each color starts with $1$ so that the two chambers glued along a facet have opposite orientations.
The pairs $(1,z)$ alone need not be independent. For example, take $p=(0,0,0,\tfrac12,\tfrac12)\in P$.
Equality in $\sigma_z\cdot p\le1$ requires $z_3=z_4=0$. Since the first three entries must have even sum,
\[
 \Act(p)=\{0,u_1,u_2,u_1+u_2\},\qquad u_1=e_0+e_1,\quad u_2=e_0+e_2.
\]
The four vectors $(1,z)$ sum to zero, but the four values of $q(z)$ sum to $0+1+1+1=1$ in $\F$.
Thus pairing along all four facets restores $(a,x)$ and changes $h$ to $h+1$.

Now let $p\in P$ be any point on exactly $k$ facets. Their orthogonal supporting hyperplanes divide a small ball $B$
about $p$ into $2^k$ sectors. Reflecting $B\cap P$ in the hyperplanes indexed by $A\subseteq\Act(p)$
gives one sector for each $A$. To distinguish the sectors it suffices for their vector labels
\[
 v+\sum_{z\in A}\lambda(z),\qquad A\subseteq\Act(p),
\]
to be distinct. If two distinct subsets gave the same vector label, subtracting the two sums would yield a nontrivial linear relation among the colors.

\begin{lem}\label{indep}
For every $p\in P$, the set of colors $\{\lambda(z):z\in\Act(p)\}$
is linearly independent over $\F$.
\end{lem}
\begin{proof}
Suppose $\sum_{w\in\Act(p)}c_w\lambda(w)=0$ with $c_w\in\F$. Fix $z\in\Act(p)$. To isolate $c_z$, define
\[
 L_z:V\longrightarrow\F,\qquad L_z(a,x,h)=(1+q(z))a+z\cdot x+h.
\]
With $z$ fixed, $1+q(z)$ is a scalar and $x\mapsto z\cdot x$ is linear, so $L_z$ is linear in $(a,x,h)$.
By~\eqref{qform}, $L_z(\lambda(w))=1+q(z)+z\cdot w+q(w)=1+q(z+w)$.
This equals $1$ if $w=z$ and $0$ otherwise, since $q(0)=0$ and distinct facets through $p$ are adjacent.
Applying $L_z$ to the relation gives
\[
 0=L_z\left(\sum_{w\in\Act(p)}c_w\lambda(w)\right)
  =\sum_{w\in\Act(p)}c_w L_z(\lambda(w))
  =\sum_{w\in\Act(p)}c_w\delta_{zw}=c_z.
\]
Since $z\in\Act(p)$ was arbitrary, all coefficients vanish.
\end{proof}

\subsection{The cyclic index}\label{sec:height}
Repeating a pairing must restore $j$, so the second increment must cancel the first.
At a ridge, both orders of reflection lead to the same sector and must give the same total increment.
It suffices that each pairing preserve the other's increment.

For $v=(a,x,h)\in V$ and $z\in E$ define $\eps:V\times E\to\{-1,1\}\subset\Z$ by
\begin{equation}\label{increment}
 \eps(v,z)=(-1)^{(1+q(z))a+z\cdot x+h+b(z)}.
\end{equation}
The exponent is in $\F$. We add the integer $\eps(v,z)$ to $j$ modulo $5m$.
The term $b(z)$ makes this rule compatible with the even sign changes in Section~\ref{sec:group}.
Under the sign change indexed by $g\in E$, the other terms in the exponent change by
$b(z+g)+b(z)$, which is canceled by replacing $b(z)$ with $b(z+g)$.

For $w\in E$, substituting $v+\lambda(w)=(a+1,x+w,h+q(w))$ into~\eqref{increment}
cancels the terms involving $v$ and $b(z)$ in the ratio. By~\eqref{qform},
\begin{equation}\label{ratio}
 \frac{\eps(v+\lambda(w),z)}{\eps(v,z)}
 =(-1)^{1+q(z)+z\cdot w+q(w)}
 =(-1)^{1+q(z+w)}.
\end{equation}
\endgroup\newpage\endgroup
\subsection{The gluing rule}\label{sec:local}
We glue corresponding facets by the identity.

\begin{defn}\label{construction}
For each $z\in E$, define $R_z:\mathcal D_m\to\mathcal D_m$ by
\begin{equation}\label{flip}
 R_z(v,j)=\big(v+\lambda(z),\,j+\eps(v,z)\big),\qquad (v,j)\in\mathcal D_m.
\end{equation}
Let $\sim$ be the equivalence relation on $\mathcal P_m$ generated by
\[
 (p,d)\sim(p,R_zd)\qquad(z\in E,\ d\in\mathcal D_m,\ p\in F_z).
\]
Set $X_m=\mathcal P_m/{\sim}$ and write $[p,d]=[p,v,j]$ for the class of $(p,d)$, where $d=(v,j)$.
\end{defn}
Two consequences of~\eqref{ratio} will be used below.
Taking $w=z$ gives $\eps(v+\lambda(z),z)=-\eps(v,z)$.
Thus $R_z^2=\mathrm{id}$, since the two increments of $j$ cancel and $2\lambda(z)=0$.
If distinct facets $F_z$ and $F_w$ meet, then $q(z+w)=1$.
In this case each pairing leaves the other's increment unchanged, so $R_zR_w=R_wR_z$.

\begin{prop}\label{chambers}
The space $X_m$ is an orientable hyperbolic five-manifold.
\end{prop}
\begin{proof}
Fix $[p,d]\in X_m$, where $d=(v,j)\in\mathcal D_m$. Let $J=\Act(p)$ and $k=|J|$.
The key point is that the same subsets of $J$ index both the chambers at $[p,d]$
and the sectors of a small ball about $p$.

\smallskip
\noindent\emph{1. The $2^k$ chambers.}
Every identification preserves $p$, so the only available pairings are $R_z$ with $z\in J$.
Since they are commuting involutions, we can reorder them and cancel repeated pairs.
Thus the representatives of $[p,d]$ are exactly $(p,d_A)$, where
\begin{equation}\label{representatives}
 d_A=\Big(\prod_{z\in A}R_z\Big)(d)
     =\left(v+\sum_{z\in A}\lambda(z),\,j_A\right),\qquad A\subseteq J.
\end{equation}
We need not compute $j_A\in\Z/(5m)$. By Lemma~\ref{indep}, the vector labels alone distinguish
all $2^k$ subsets.

\smallskip
\noindent\emph{2. A ball around $[p,d]$.}
Take a small open ball $B\subset\HH^5$ about $p$ meeting only the supporting hyperplanes
through $p$. For $z\in J$, let $\rho_z:B\to B$ be reflection in the hyperplane supporting $F_z$.
These hyperplanes are mutually orthogonal by Lemma~\ref{links}(\ref{links:angles}), so $k\le 5$
and the reflections commute. For each $A\subseteq J$, put
\[
 \rho_A=\prod_{z\in A}\rho_z:B\longrightarrow B,\qquad B_A=\rho_A(B\cap P).
\]
We map each of the $2^k$ sectors $B_A$ into the chamber labeled by $d_A$ as follows.
\[
 \varphi:B\longrightarrow X_m,\qquad
 \varphi(y)=[\rho_A^{-1}(y),d_A]\quad (y\in B_A).
\]
To check that $\varphi$ is well defined, suppose $y\in B_A\cap B_{A'}$ for $A,A'\subseteq J$.
Let $\Delta=(A\setminus A')\cup(A'\setminus A)$ be their symmetric difference.
For each $z\in\Delta$, the two sectors lie in opposite closed half-spaces bounded by the hyperplane
supporting $F_z$. Hence $y$ lies on that hyperplane and $\rho_z(y)=y$. Since the reflections are commuting
involutions, $\rho_{A'}^{-1}=\rho_A^{-1}\rho_\Delta$. Thus
\[
 q:=\rho_A^{-1}(y)=\rho_{A'}^{-1}(y)\in B\cap P,\qquad
 \rho_z(q)=\rho_A^{-1}(\rho_z(y))=q\quad(z\in\Delta).
\]
In particular, $q\in F_z$ for every $z\in\Delta$. By~\eqref{representatives}, the commuting
involutions $R_z$ with $z\in J$ satisfy
\[
 d_{A'}=\Big(\prod_{z\in\Delta}R_z\Big)d_A.
\]
All these pairings are allowed at $q$, so $[q,d_A]=[q,d_{A'}]$. Thus $\varphi$ is well defined.

The inverse on $\varphi(B)$ sends $[q,d_A]$ to $\rho_A(q)$.
This respects each gluing along $F_z$ because $\rho_z$ fixes $q\in B\cap F_z$.
Pasting on the closed sectors gives continuity of $\varphi$, and the quotient topology gives
continuity of its inverse. Since no other facets meet $B$, the image is open.
Chart transitions are isometries on chamber interiors and extend across shared facets
by reflection in both charts.

The continuous projection $\pi_P:X_m\to P$, $[p,d]\mapsto p$, separates points over
different base points. Distinct classes over the same $p$ use disjoint sets of labels and hence
have disjoint chart neighborhoods. Thus $X_m$ is Hausdorff. A countable family of charts
suffices since their preimages cover the second-countable space $\mathcal P_m$.
Hence $X_m$ is a hyperbolic five-manifold without boundary.

\smallskip
\noindent\emph{3. Orientation.}
For $v=(a,x,h)$, orient $P_{(v,j)}$ by $(-1)^a$ relative to $P$.
Each pairing changes $a$ to $a+1$ and glues by the identity. The two induced boundary
orientations are therefore opposite, so the chamber orientations fit together.
\end{proof}

\newpage
\subsection{Cusp sections and completeness}\label{sec:ends}
Choose $t_0>1$ large enough that the ten closed regions of height at least $t_0$
in $P$ are disjoint, as in Lemma~\ref{links}(\ref{links:cube}). For each ideal vertex
$\nu\in Q\setminus P$, glue the four-cubes at height $t_0$ at $\nu$ in all chambers.
Denote their union in $X_m$ by $\Sigma_\nu$. We do not assume that $X_m$ is connected.

\begin{prop}\label{ends}
Every component of $X_m$ is complete and has finite volume. The cusps of $X_m$ correspond
to the connected components of the ten disjoint sections $\Sigma_\nu$.
\end{prop}
\begin{proof}
\emph{The truncations agree.}
For $\nu\in Q\setminus P$, choose a signed coordinate permutation $D:\R^5\to\R^5$ with
$DP=P$ and $D\nu=e_0$. Since $(Dp)_0=\nu\cdot p$ and $\|Dp\|=\|p\|$, Table~\ref{tab:upper}
applied to $Dp$ gives the height at $\nu$,
\[
 t_\nu:B^5\longrightarrow(0,\infty),\qquad
 t_\nu(p)=\frac{\sqrt{1-\|p\|^2}}{1-\nu\cdot p}.
\]
Each pairing fixes $p$, so it preserves every $t_\nu$. Thus sections at distinct vertices
remain disjoint after gluing. Any signed coordinate permutation $D$ preserving $P$ satisfies
\begin{equation}\label{height-equivariant}
 t_{D\nu}(Dp)=t_\nu(p),
\end{equation}
since $D$ preserves norms and dot products.

\smallskip
\noindent\emph{Each connected section gives one end.}
In upper half-space coordinates at $\nu$, each chamber above $t_0$ is the product of
a four-cube with $(t_0,\infty)$. Its lateral faces are vertical, so the same cube faces
are glued at every height. Reflection in a vertical hyperplane restricts to a Euclidean
reflection on each horizontal plane. The ball charts of Proposition~\ref{chambers} therefore
restrict to flat four-dimensional charts on $\Sigma_\nu$.

Since $\Sigma_\nu$ consists of finitely many compact cubes, it is a closed flat four-manifold. Let $B_0$ be a component with induced metric $g_0$. In terms of the
depth $r=\log(t/t_0)$, the end over $B_0$ has the form
\[
 B_0\times[0,\infty),\qquad ds^2=dr^2+e^{-2r}g_0.
\]
These products account for all the ends, since the finitely many truncated chambers
form a compact set after gluing.

\smallskip
\noindent\emph{Completeness and volume.}
Each component $X$ of $X_m$ contains a chamber and hence a point $o$ in the compact
truncated part. Any path from $o$ to depth $r$ must pass through the base of that end
and has length at least $r$, since $ds\ge |dr|$. Thus for $R>0$ the closed ball
$\overline B_X(o,R)$ lies in the truncated part together with the finitely many compact
collars $B_0\times[0,R]$. It is closed in this compact union, so it is compact.
By Hopf--Rinow, $X$ is complete. Its volume is finite by Lemma~\ref{links}(\ref{links:cube}),
since it consists of finitely many chambers.
\end{proof}

\newpage
\section{A free action on \texorpdfstring{$X_m$}{Xm} and the quotient \texorpdfstring{$M_m$}{Mm}}\label{sec:action}
\newcounter{grpaction}
\newcommand{\groupaction}[2]{\par\smallskip\noindent
 \refstepcounter{grpaction}\label{#1}\textbf{(\thegrpaction)}\enspace\emph{#2.}\enspace\ignorespaces}
\begingroup\linespread{0.96}\selectfont
\setlength{\abovedisplayskip}{3pt}\setlength{\belowdisplayskip}{3pt}
\setlength{\abovedisplayshortskip}{1pt}\setlength{\belowdisplayshortskip}{2pt}
We construct a group $H$ acting freely on $X_m$ and transitively on the ideal vertices of $P$.

\subsection{The group \texorpdfstring{$H$}{H} and its action on \texorpdfstring{$P$}{P}}\label{sec:lift}
Recall from Section~\ref{sec:chamber} that $C:I\to I$ is the cyclic permutation $i\mapsto i+1$ of $I=\Z/5$.
We also write $C$ for the induced linear maps on $\F^5$ and $\R^5$.
In both spaces, $C$ moves the entry in position $i$ to position $i+1$ modulo five. Thus
\[
 C(x_0,x_1,x_2,x_3,x_4)=(x_4,x_0,x_1,x_2,x_3).
\]
For the standard basis vectors we have $Ce_i=e_{i+1}$ for all $i\in I$. In particular, $Ce_4=e_0$.

We first use the action of $\Z/5$ on $E$ to define the semidirect product $H$, then combine the
actions of its two factors on $P$ to obtain the action we will lift to $X_m$.

\groupaction{act:cyclicE}{$\Z/5$ acts on $E$}
Since $C$ preserves $E$ and $C^5=1$, we have
\[
 (\Z/5)\times E\longrightarrow E,\qquad r\cdot f=C^rf.
\]
This action defines the semidirect product $H=E\rtimes_C(\Z/5)$ of order $80$, with multiplication
\[
 (g,r)(f,s)=(g+C^rf,r+s),\qquad f,g\in E,\quad r,s\in\Z/5.
\]
Set $S_g=(g,0)$ and $U=(0,1)$ in $H$. Every element has a unique expression $(g,r)=S_gU^r$.

\groupaction{act:cyclicP}{$\Z/5$ acts on $P$}
The same permutation of coordinates gives
\[
 (\Z/5)\times P\longrightarrow P,\qquad r\cdot p=C^rp.
\]
Indeed, $C\sigma_z=\sigma_{Cz}$, so $C$ preserves $P$ and sends $F_z$ to $F_{Cz}$.

\groupaction{act:signP}{$E$ acts on $P$}
For $g\in E$, define $D_g:\R^5\to\R^5$ by $(D_gp)_i=(-1)^{g_i}p_i$. The action is
\[
 E\times P\longrightarrow P,\qquad g\cdot p=D_gp.
\]
For $p\in P$, we have $\|D_gp\|=\|p\|<1$ and $\sigma_{z+g}\cdot D_gp=\sigma_z\cdot p\le1$ for every $z\in E$.
Since $z\mapsto z+g$ permutes $E$, these are all the defining inequalities of $P$. Thus $D_gP\subseteq P$,
and $D_g^2=1$ gives the reverse inclusion. Moreover, $\sigma_z\cdot p=1$ if and only if $\sigma_{z+g}\cdot D_gp=1$, so $D_gF_z=F_{z+g}$. The action law follows from $D_gD_f=D_{g+f}$.

\groupaction{act:HP}{$H$ acts on $P$}
Combining the two actions gives
\[
 H\times P\longrightarrow P,\qquad (g,r)\cdot p=D_gC^rp.
\]
First, $C^rD_f=D_{C^rf}C^r$. Indeed, for $f\in E$, $r\in\Z/5$, $p\in P$ and $i\in I$,
\[
 (C^rD_fp)_i=(D_fp)_{i-r}=(-1)^{f_{i-r}}p_{i-r}
 =(-1)^{(C^rf)_i}(C^rp)_i=(D_{C^rf}C^rp)_i.
\]
Using $D_gD_{C^rf}=D_{g+C^rf}$, we obtain
\[
 (D_gC^r)(D_fC^s)=D_g(C^rD_f)C^s
 =D_gD_{C^rf}C^rC^s=D_{g+C^rf}C^{r+s}.
\]
This is the map corresponding to $(g,r)(f,s)$ in $H$, and $(0,0)$ acts as the identity.

\groupaction{act:vertices}{$H$ acts on the ideal vertices of $P$}
The same maps preserve $Q$ and induce
\[
 H\times(Q\setminus P)\longrightarrow Q\setminus P,\qquad
 (g,r)\cdot\nu_{i,u}=\nu_{i+r,\,u+g_{i+r}}.
\]
For each $i\in I$, choose $k\in I$ with $k\ne i$. Then
\[
 (0,i)\cdot e_0=C^ie_0=e_i,\qquad
 (e_i+e_k,i)\cdot e_0=D_{e_i+e_k}C^ie_0=-e_i.
\]
Thus the orbit of $e_0$ consists of all ten ideal vertices, so the action on $Q\setminus P$ is transitive.

\subsection{Chamber labels and the disjoint union of chambers}\label{sec:labels}
The cyclic permutation of the coordinates induces the linear map
\[
 \widehat C:V\longrightarrow V,\qquad \widehat C(a,x,h)=(a,Cx,h).
\]
For $a\in\F$ define the quadratic form $Q_a:E\to\F$ by $Q_a(z)=a q(z)+b(z)$.
For $g\in E$ define the affine map
\[
 A_g:V\longrightarrow V,\qquad
 A_g(a,x,h)=(a,\,x+(T+a)g,\,h+x\cdot g+Q_a(g)).
\]
Since $D_gF_z=F_{z+g}$, the linear part of $A_g$ must send $\lambda(z)$ to $\lambda(z+g)$.
We choose the translation part to preserve the increment of $j$ (Section~\ref{sec:group}).

\groupaction{act:labels}{$H$ acts on the set $\mathcal D_m$ of chamber labels}
\[
 H\times\mathcal D_m\longrightarrow\mathcal D_m,\qquad
 (g,r)\cdot(v,j)=(A_g\widehat C^rv,\,j+mr).
\]

\groupaction{act:disjoint}{$H$ acts on the disjoint union $\mathcal P_m=P\times\mathcal D_m$}
We combine (\ref{act:HP}) and (\ref{act:labels}) to obtain
\[
 H\times\mathcal P_m\longrightarrow\mathcal P_m,\qquad
 (g,r)\cdot(p,v,j)=(D_gC^rp,\,A_g\widehat C^rv,\,j+mr).
\]

\newpage
\enlargethispage{10pt}\noindent\emph{Verification of the action laws.}
We need only check (\ref{act:labels}), since (\ref{act:disjoint}) is a product action. The formula depends only
on $r\bmod 5$ as $\widehat C^5=1$ and $5m=0$ in $\Z/(5m)$. Since $A_0=\mathrm{id}_V$, the identity acts trivially.

By Lemma~\ref{quad}, for $a\in\F$ and $z,g\in E$ we have
\[
 Q_a(z+g)=Q_a(z)+Q_a(g)+z\cdot(T+a)g.
\]
For $f,g\in E$, the composition $A_gA_f$ fixes $a$ and adds $(T+a)(f+g)$ to $x$.
The total change in $h$ is
\[
 x\cdot(f+g)+Q_a(f)+Q_a(g)+g\cdot(T+a)f=x\cdot(f+g)+Q_a(f+g).
\]
Thus $A_gA_f=A_{g+f}$.
Since $C$ preserves $q$, $b$ and the dot product and commutes with $T$, we have
$\widehat C^r A_f=A_{C^rf}\widehat C^r$. Thus
\[
 (A_g\widehat C^r)(A_f\widehat C^s)
 =A_gA_{C^rf}\widehat C^{r+s}=A_{g+C^rf}\widehat C^{r+s}.
\]
The shifts of $j$ add to $ms+mr=m(r+s)$, so both coordinates obey the group law of $H$.
\subsection{Descent to the glued manifold}\label{sec:group}
To descend to $X_m$, action~(\ref{act:disjoint}) must preserve the gluing relation.
Since $(g,r)=S_gU^r$, it suffices to check the restrictions to the two factors of $H$.

\smallskip\noindent\textbf{(\ref{act:disjoint}a)}\enspace\emph{$\Z/5$ acts on $\mathcal P_m$.}
\[
 (\Z/5)\times\mathcal P_m\longrightarrow\mathcal P_m,\qquad
 r\cdot(p,v,j)=U^r(p,v,j)=(C^rp,\widehat C^rv,j+mr).
\]
\smallskip\noindent\textbf{(\ref{act:disjoint}b)}\enspace\emph{$E$ acts on $\mathcal P_m$.}
\[
 E\times\mathcal P_m\longrightarrow\mathcal P_m,\qquad
 g\cdot(p,v,j)=S_g(p,v,j)=(D_gp,A_gv,j).
\]
\groupaction{act:quotient}{$H$ acts on the glued manifold $X_m$}
We check that the image is independent of the representative.

\begin{lem}\label{action}
The action of $H$ on $\mathcal P_m$ induces an action by orientation-preserving isometries
\begin{equation}\label{action-formula}
 H\times X_m\longrightarrow X_m,\qquad (g,r)\cdot[p,v,j]=[D_gC^rp,\,A_g\widehat C^rv,\,j+mr].
\end{equation}
\end{lem}
\begin{proof}
Fix $z\in E$, $p\in F_z$ and $(v,j)\in\mathcal D_m$. We check that $U$ and each $S_g$ preserve the identification
\[
 (p,v,j)\sim(p,v+\lambda(z),\,j+\eps(v,z)).
\]

\smallskip
\noindent\emph{The cyclic permutation $U$.}
Both images lie over $Cp\in F_{Cz}$.
Since $C$ preserves the two quadratic forms and the dot product,
\[
 \widehat C\lambda(z)=\lambda(Cz),\qquad \eps(\widehat Cv,Cz)=\eps(v,z).
\]
Thus the new chamber labels are $(\widehat Cv,j+m)$ and
\[
 (\widehat C(v+\lambda(z)),\,j+\eps(v,z)+m)=R_{Cz}(\widehat Cv,j+m).
\]
The images are therefore identified along $F_{Cz}$.

\smallskip
\noindent\emph{The even sign changes $S_g$.}
For $g\in E$, both images lie over $D_gp\in F_{z+g}$.
Their chamber labels are
\[
 (A_gv,j)\quad\text{and}\quad (A_g(v+\lambda(z)),\,j+\eps(v,z)).
\]
To show that the second label equals $R_{z+g}(A_gv,j)$, we verify the two identities
\begin{equation}\label{compat}
 A_g(v+\lambda(z))=A_gv+\lambda(z+g),\qquad \eps(A_gv,z+g)=\eps(v,z).
\end{equation}
For the first, write $v=(a,x,h)$. The translation part of $A_g$ cancels, and~\eqref{qform} gives
\[
 A_g(v+\lambda(z))-A_gv=(1,z+g,q(z)+z\cdot g+q(g))=\lambda(z+g).
\]
For the second, write~\eqref{increment} as $\eps(v,z)=(-1)^{a+h+x\cdot z+Q_a(z)}$.
By the identity for $Q_a$ in Section~\ref{sec:labels},
\[
 \eps(A_gv,z)
 =(-1)^{a+h+x\cdot(z+g)+Q_a(g)+Q_a(z)+z\cdot(T+a)g}
 =\eps(v,z+g).
\]
Replacing $z$ by $z+g$ gives the second identity in~\eqref{compat}.
Thus $S_g$ preserves the identification. Equivalently, on the chamber labels we have
\[
 S_g R_z=R_{z+g} S_g\qquad (g,z\in E).
\]

\smallskip
\noindent\emph{The induced action.}
Both $U$ and every $S_g$ preserve the generating identifications and hence the equivalence
relation they generate. Thus for every $W=S_gU^r\in H$ and $\xi,\eta\in\mathcal P_m$,
\[
 \xi\sim\eta\quad\Longrightarrow\quad W\xi\sim W\eta .
\]
It follows that~\eqref{action-formula} is well defined. The action laws on $\mathcal P_m$ pass to $X_m$.

Each $W$ and its inverse act by isometries on the chambers, so they preserve the path metric
after gluing. Even sign changes and five-cycles have determinant one. Since $W$ also preserves
$a$, it preserves the orientation of $X_m$ defined in Proposition~\ref{chambers}.
\end{proof}

\endgroup\newpage
\subsection{Freeness on the glued manifold}\label{sec:free}
If an element of $H$ fixes a point of $X_m$, it permutes the representatives of that point in $\mathcal P_m$.
We use this permutation to rule out a nontrivial cyclic shift and then consider the sign changes.

\begin{prop}\label{free}
The action of $H$ on $X_m$ is free.
\end{prop}
\begin{proof}
Suppose $W=S_gU^r\in H$ fixes $[p,v,j]\in X_m$, where $g\in E$, $r\in\Z/5$,
$v=(a,x,h)\in V$ and $j\in\Z/(5m)$. We prove that $r=0$ and $g=0$.

\smallskip
\noindent\emph{The cyclic index forces $r=0$.}
Let $\mathcal R\subset\mathcal P_m$ be the set of representatives of $[p,v,j]$.
By~\eqref{representatives} and Lemma~\ref{indep}, $|\mathcal R|=2^k$ with $k=|\Act(p)|$.
Since $W$ fixes $[p,v,j]$ in $X_m$, its action on $\mathcal P_m$ permutes $\mathcal R$. The sum of the cyclic indices of all
representatives, taken in $\Z/(5m)$, is therefore unchanged. But $W$ adds $mr$ to each index, so
\[
 2^k mr\equiv 0\pmod{5m}.
\]
Thus $2^k r=0$ in $\Z/5$. Since $2^k$ is invertible modulo five, $r=0$.

\smallskip
\noindent\emph{The sign change must be trivial.}
We now have $W=S_g$. Write $d=(v,j)\in\mathcal D_m$ and $J=\Act(p)$.
Since $S_g$ fixes $[p,d]$ and every gluing preserves the point of $P$, we have $D_gp=p$.
As $D_gF_z=F_{z+g}$, the translation $z\mapsto z+g$ permutes $J$.
By~\eqref{representatives} and Lemma~\ref{indep}, there is a unique subset $A\subseteq J$ such that
\[
 S_gd=(A_gv,j)=d_A.
\]
Set $A+g=\{z+g:z\in A\}\subseteq J$. We claim that $A+g=A$. Indeed, $S_g^2=1$ and
$S_gR_z=R_{z+g}S_g$ by~\eqref{compat}, so
\[
 d=S_gd_A=S_g\Big(\prod_{z\in A}R_z\Big)d
   =\Big(\prod_{z\in A}R_{z+g}\Big)d_A.
\]
The last product is its own inverse, since its factors are commuting involutions.
Applying it to both sides gives
\[
 d_{A+g}=\Big(\prod_{z\in A}R_{z+g}\Big)d=d_A.
\]
By uniqueness, $A+g=A$.

Suppose $g\ne0$. Translation by $g$ then partitions $A$ into pairs $\{z,z+g\}$.
Each pair sums to $g$, so comparison of the $x$-coordinates in $S_gd=d_A$ gives
\[
 (T+a)g=\sum_{z\in A}z\in\{0,g\}.
\]
Thus either $(T+a)g=0$ or $(T+a+1)g=0$. Since $a\in\F$, the two operators are $T$
and $T+1$ in some order. Both are invertible by Lemma~\ref{quad}, a contradiction.
Hence $g=0$ and $W$ is the identity.
\end{proof}
\subsection{The quotient and its volume}\label{sec:volumes}
By Lemma~\ref{action} and Proposition~\ref{free}, $H$ acts freely on $X_m$ by orientation-preserving isometries.
Since $H$ is finite, each point has a ball whose $80$ translates are pairwise disjoint.
Hence $M_m=X_m/H$ is an orientable hyperbolic manifold and the quotient map
$\pi:X_m\to M_m$ is an $80$-sheeted Riemannian covering.

Every geodesic in $M_m$ lifts to a geodesic in a component of $X_m$.
That component is complete by Proposition~\ref{ends},
so the lift extends for all time. Projecting back extends the original geodesic.
Thus every component of $M_m$ is complete.

The $320m$ chambers of $X_m$ have disjoint interiors and their facets
have measure zero. Hence
\begin{equation}\label{volume}
 \vol(M_m)=\frac{\vol(X_m)}{80}
          =\frac{320m}{80}\,\vol(P)=4m\,\vol(P).
\end{equation}
\newpage
\section{The unique cusp and connectedness}\label{sec:cusp}
We count the cusps of $X_m$ before taking the quotient. By Proposition~\ref{ends}, it suffices to
count the connected components of each section $\Sigma_\nu$.

\begin{prop}\label{twenty}
The manifold $X_m$ has exactly twenty cusps, two for each ideal vertex of $P$.
The group $H$ acts transitively on these twenty cusps.
\end{prop}
\begin{proof}
For $W=(g,r)\in H$, the map $D=D_gC^r$ satisfies $t_{D\nu}(Dp)=t_\nu(p)$ by~\eqref{height-equivariant}.
Hence $W$ sends $\Sigma_\nu$ onto $\Sigma_{D\nu}$. Since $H$ acts transitively on the ten ideal
vertices of $P$, we need only prove that $\Sigma_{e_0}$ has two components and that some
element fixing $e_0$ exchanges them.

\smallskip
\noindent\emph{1. Two families of cubes at $e_0$.}
For $d=(v,j)\in\mathcal D_m$, write $v=(a,x,h)\in V$ and let $K_d\subset\Sigma_{e_0}$ be
the image of the cube at $e_0$ in chamber $P_d$. The eight facets incident to $e_0$ have labels
\[
 E_0=\{z\in E:z_0=0\}.
\]
For each $z\in E_0$, the cubes $K_d$ and $K_{R_zd}$ share a three-dimensional face.
Such a pairing replaces $x$ by $x+z$, leaving $x_0$ fixed. These are the only pairings on
this section. Hence the cubes with $x_0=0$ and those with $x_0=1$ form two disjoint nonempty
compact sets. We show that each is connected.

\smallskip
\noindent\emph{2. A basis for the vector labels with $x_0=0$.}
These labels form the five-dimensional subspace $V_0=\F\oplus E_0\oplus\F$ of $V$.
Take $p=(1/2,1/2,0,0,0)\in P$. Since $\sigma_z\cdot p=1$ exactly when $z_0=z_1=0$,
\[
 \Act(p)=\{z\in E_0:z_1=0\}.
\]
The four colors indexed by $\Act(p)$ are linearly independent by Lemma~\ref{indep}.
All four have $x_1=0$, whereas $\lambda(d_0)$ has $x_1=1$ for
$d_0=e_1+e_2+e_3+e_4\in E_0$. Together they form a basis of $V_0$.

Write $v\in V_0$ as a sum of these basis vectors. Starting at $K_{(v,j)}$, apply the corresponding
pairings in any fixed order. Each step joins two cubes along a face because its facet label lies in $E_0$.
The final vector label is $v+v=0_V$, where $0_V=(0,0,0)$. Thus we reach $K_{(0_V,j')}$ for some
$j'\in\Z/(5m)$.

\smallskip
\noindent\emph{3. Connecting the cyclic indices.}
It remains to connect the cubes labeled $(0_V,j)$ for all $j\in\Z/(5m)$.
Use the opposite facets labeled $0$ and $d_0$ in Table~\ref{tab:normals}.
Since $q(d_0)=0$, $b(d_0)=1$ and $x\cdot d_0=x_0=0$, equation~\eqref{increment} gives
\[
 \eps(v,0)=(-1)^{a+h},\qquad \eps(v,d_0)=(-1)^{a+h+1}.
\]
Starting with $0_V$, apply $R_0$ when $a=0$ and $R_{d_0}$ when $a=1$.
Both flip $a$ and keep $h=0$, so the cyclic index increases by one at each step. We obtain
\[
\begin{aligned}
 ((0,0,0),j)&\xrightarrow{R_0}((1,0,0),j+1)
 \xrightarrow{R_{d_0}}((0,d_0,0),j+2)\\
 &\xrightarrow{R_0}((1,d_0,0),j+3)
 \xrightarrow{R_{d_0}}((0,0,0),j+4).
\end{aligned}
\]
Since $m$ is odd, $\gcd(4,5m)=1$. Repetition reaches every cyclic index, so the cubes
with $x_0=0$ form a connected set.

\smallskip
\noindent\emph{4. Exchanging the two families.}
Take $g=e_1+e_2\in E$. Since $g_0=0$, $D_g$ fixes $e_0$. Under $S_g$ the middle coordinate of
$v$ becomes $x+(T+a)g$, whose zeroth entry is
\[
 x_0+g_1+g_4+ag_0=x_0+1.
\]
Thus $S_g$ exchanges the two families. The second is connected because the first is,
so $\Sigma_{e_0}$ has exactly two components.

Every ideal vertex therefore contributes two cusps, giving $10\cdot 2=20$ in all.
Every cusp can be moved to one of the two at $e_0$, and $S_g$ exchanges these two.
Thus all twenty cusps lie in one $H$-orbit.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{main}]
Let $\Sigma\subset X_m$ be the union of the ten sections $\Sigma_\nu$.
By Proposition~\ref{twenty}, $H$ permutes the components of $\Sigma$ transitively.
Consequently $\Sigma/H$ is connected, since it is the image of any one component.

Outside the compact truncation, $X_m$ has the product form $\Sigma\times(0,\infty)$
of Proposition~\ref{ends}. Each element of $H$ preserves the depth $r$ by~\eqref{height-equivariant}.
It sends the unit normal geodesic starting at a point of $\Sigma$ and pointing into an end
to the corresponding geodesic at its image. The quotient of this region is therefore
\[
 (\Sigma/H)\times(0,\infty).
\]
Since $\Sigma/H$ is connected, $M_m$ has exactly one cusp.

The image of every chamber in $M_m$ is connected and meets $\Sigma/H$.
These images cover $M_m$, so $M_m$ is connected.

Section~\ref{sec:volumes} gives orientability, completeness and the finite volume $4m\,\vol(P)$.
Since $\vol(P)>0$, these volumes are distinct for distinct positive odd integers $m$.
The manifolds are therefore pairwise non-isometric.
\end{proof}

\medskip
\noindent\textbf{AI use.}
The author obtained these results through discussions with generative AI
and used it to check the construction and prepare the manuscript.
The author is currently verifying the proofs.


\begin{thebibliography}{99}
\bibitem{K3} R. \.I. Baykur, R. C. Kirby and D. Ruberman (eds.),
\emph{K3: A New Problem List in Low-Dimensional Topology},
Mathematical Surveys and Monographs \textbf{295},
American Mathematical Society, Providence, RI, 2026.
\bibitem{CR} J. G. Chen and E. Rizzi,
\emph{Cusp-transitive $4$-manifolds with every cusp section},
Algebr. Geom. Topol. \textbf{26} (2026), 1077--1093.
\bibitem{FZ} F. T. Farrell and S. Zdravkovska,
\emph{Do almost flat manifolds bound?}
Michigan Math. J. \textbf{30} (1983), 199--208.
\bibitem{IMM} G. Italiano, B. Martelli and M. Migliorini,
\emph{Hyperbolic $5$-manifolds that fiber over $S^1$},
Invent. Math. \textbf{231} (2023), 1--38.
\bibitem{KM} A. Kolpakov and B. Martelli,
\emph{Hyperbolic four-manifolds with one cusp},
Geom. Funct. Anal. \textbf{23} (2013), 1903--1933.
\bibitem{KMT} A. Kolpakov, B. Martelli and S. Tschantz,
\emph{Some hyperbolic three-manifolds that bound geometrically},
Proc. Amer. Math. Soc. \textbf{143} (2015), 4103--4111.
\bibitem{LR00} D. D. Long and A. W. Reid,
\emph{On the geometric boundaries of hyperbolic $4$-manifolds},
Geom. Topol. \textbf{4} (2000), 171--178.
\bibitem{LR} D. D. Long and A. W. Reid,
\emph{All flat manifolds are cusps of hyperbolic orbifolds},
Algebr. Geom. Topol. \textbf{2} (2002), 285--296.
\bibitem{McR} D. B. McReynolds,
\emph{Controlling manifold covers of orbifolds},
Math. Res. Lett. \textbf{16} (2009), 651--662.
\bibitem{Riz} E. Rizzi,
\emph{Some cusp-transitive hyperbolic $4$-manifolds},
Geom. Dedicata \textbf{219} (2025), Paper No.~61.
\end{thebibliography}
\end{document}